\documentclass[10pt,a4paper]{amsart}
\ifdefined\pdfmapfile
\pdfmapfile{+cm.map}
\pdfmapfile{+cmextra.map}
\pdfmapfile{+symbols.map}
\pdfmapfile{+euler.map}
\pdfmapfile{+latxfont.map}
\pdfmapfile{+lm.map}
\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb}
\usepackage[a4paper,textwidth=427pt,textheight=731pt,top=54pt,centering]{geometry}
\usepackage[hidelinks]{hyperref}

\hypersetup{pdftitle={Finite models of arithmetic comparison: rank, degree, and compatibility},pdfauthor={Lucas Duchet-Annez}}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\Q}{\mathbf Q}
\newcommand{\R}{\mathbf R}
\newcommand{\Z}{\mathbf Z}
\newcommand{\OO}{\mathcal O}

\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\ord}{ord}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\covol}{covol}
\DeclareMathOperator{\im}{im}
\title[Finite models of arithmetic comparison]{Finite models of arithmetic comparison: rank, degree, and compatibility}
\author{Lucas Duchet-Annez}
\address{ORCID: \href{https://orcid.org/0009-0000-3038-308X}{0009-0000-3038-308X}}
\subjclass[2020]{Primary 11G50, 11H06; Secondary 11A07, 11S80, 14G40.}
\keywords{Arithmetic comparison, character grids, covolume, congruence lattices, discrete residues}
\begin{document}
\begin{abstract}
We compare three requirements for finite models of arithmetic
comparison: identifying largest section spaces, recovering degree,
and supporting compatible local comparisons at unbounded depths.
A polynomial character grid gives exact two-order section ranks
and a positive local index, but its Euclidean slope transform
collapses under every algebraic rescaling. A sharp three-sublattice
covolume bound, with triangular equality, obstructs simultaneous
approximations in ordinary stable lattices. For prescribed maps at
finitely many primes we determine the least compatible rational
rank, even with sublinear local input defects, and the exact index
at that rank. It can exceed the rank required by every prime pair.
Finally, an orbit residue shows how augmented local tests can hide
a mixed obstruction. Each assertion is proved in its specified
polynomial, lattice, or difference-ring model; no global arithmetic
shtuka is constructed.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}

A finite model of arithmetic comparison can succeed in one respect
and fail in another. Ranks of evaluation maps need not determine
degrees of their kernels. A system of restrictions on smaller and
smaller windows may describe compatible finite images without
giving a fixed rational graph. And commutation after mapping to a
product of local rings need not give commutation before making that
map.

We study all three distinctions in explicit polynomial and lattice
models. The organizing principle is to keep the objects being
compared fixed: the same evaluation maps before and after
specialization, the same ambient lattice for simultaneous
approximations, and the same rational span when passing to longer
prime windows. If one of these changes, success of a comparison
must be tested anew. All theorems below are over ordinary fields,
discrete valuation rings or Euclidean integer lattices. The
arithmetic setting of \cite{RH} motivates the comparisons, but
none of its main theorems is an input.

\subsection{The results}

\textbf{Ranks and degrees.}
On one multiplicative character grid the forward and reverse thin
tests determine the same largest limiting polynomial space. Its
rank agrees with the geometric slope transform. At a chosen prime,
the same grid has a positive joint index and a projected divisibility
bound. Every algebraic change of the common scale preserves the
generic section ranks. Nevertheless in the number-field coefficient
metric the slope transform vanishes at every fixed finite tilt for
every positive-area profile. This is a uniform height obstruction,
not a failure at a small list of points.

\textbf{Simultaneous approximation.}
In an ordinary unimodular Euclidean lattice of rank \(2r\),
three pairwise complementary rank-\(r\) sublattices have mean
log covolume at least \(\frac r2\log(2/\sqrt3)\). Equality
forces a triangular-plane factor, and the lower bound is stable
under errors of sublinear rank. A separate coordinate rigidity
estimate gives a rectangle bound in the standard integer metric.
These results rule out some degree-preserving approximations
even when the individual rank formulas are known.

\textbf{Finite restrictions and fixed rational realizations.}
For two prescribed integral maps whose difference has rank \(t\),
rank-\(d+e\) realizations at comparable logarithmic depths \(D\)
have optimal cost \((t+e)D+O(1)\), for \(0\le e\le t\).
At arbitrarily large depths in one rational span, the minimum
rank is instead \(d+t\).
The common-span criterion extends to finitely many primes:
the extra rank is the dimension of the sum of the images of the
differences from one reference map. This can be strictly larger
than the extra rank seen by every pair of primes. The criterion
persists if the local input defects are sublinear in the depth.
The minimum-rank system has an exact index, while its literal
integral intersection is governed by a different invariant, the
common equalizer of the local maps.

Finally, a simple two-variable calculation gives a separate
failure of testing on an augmented product. Opposite
unipotent directions commute after the mixed augmentation
products are killed, but their prescribed first variations
admit no second-order commuting lift in the full ring with
finitely many pole translates.

\subsection{Scope and relation to earlier work}

The character-grid comparison and the Euclidean covolume
obstruction were developed in \cite{Grid,Covol}, respectively;
we give their proofs here and use common notation to separate
their conclusions. Prior to Version~1 of \cite{Covol} and the
present paper (20 December 2026), the main Euclidean covolume
obstructions of Section~\ref{sec:euclidean} were established by
D.~C.~Baker in \cite{BakerUniform} (Version~1 posted
16 December 2026, \href{https://doi.org/10.5281/zenodo.25309745}{doi:10.5281/zenodo.25309745};
Version~2, \href{https://doi.org/10.5281/zenodo.25553754}{doi:10.5281/zenodo.25553754}):
specifically, the sharp three-sublattice bound and its
hexagonal-tensor equality characterization
(Theorem~\ref{thm:equality}) are the unimodular special case of
Baker's Theorem~7 (the diamond inequality), and the general-\(k\)
leading floor \(\frac r4\log\frac{2(k-1)}{k}\) in
Theorem~\ref{thm:mean} matches the uniform archimedean floor
per rank-\(2\) block proved in Baker's Theorem~23. Moreover,
the coordinate and rectangle stability bounds
(Lemma~\ref{lem:coord} and Proposition~\ref{prop:rectangle})
are closely parallel to the quantitative rank-distance stability
and tensor-rigidity theorems for Hermitian lattices in Baker's
companion preprint \cite{BakerHarper} (Version~1 posted
16 December 2026, \href{https://doi.org/10.5281/zenodo.25293161}{doi:10.5281/zenodo.25293161};
Version~2, \href{https://doi.org/10.5281/zenodo.25553691}{doi:10.5281/zenodo.25553691}).
We credit these prior results explicitly in
Section~\ref{sec:euclidean}, while keeping our self-contained
proofs with explicit quadratic remainder and pairwise index
terms for the synthesis with Sections~\ref{sec:polynomial},
\ref{sec:transport}, and~5.
The finite two-prime cost and the finite-set
common-span criterion are proved here in the ordinary lattice
setting. The branch-power and jet comparisons of \cite{Fontaine}
concern a different problem: comparing integral jets or the
kernels of evaluations at a fixed mark. A kernel of a jet map
does not by itself specify either a Euclidean degree or a
comparison along moving graphs.

For related context, Le Blanc \cite{LB} develops integral
power-map comparisons and slope filtrations in a global
shtuka framework. We do not identify our finite models with
his global objects. The rules motivating our two-order
tests appear in \cite[Theorem 10.19 and (10.45)]{RH}; in
particular, that theorem assumes more than the rank and
index identities isolated here. The arguments below give
neither an absolute shtuka nor arithmetic Frobenius
compatibility at distinct primes. Those are different
assertions from the compatibility of prescribed graphs.

\subsection{Conventions}

For a Euclidean lattice \(L\) write \(h(L)=\log\covol(L)\),
where the covolume is measured in its real span. A rational
subspace of an ambient lattice has the metric of its
saturation unless the lattice used is explicitly given.
A generic cut in the polynomial sections below simply means
a subspace over the indicated field; a limiting cut is
represented by a sequence of such subspaces modulo vanishing
normalized rank distance.

The normalization is part of every statement. The polynomial
grid has one divisor for ranks and a second one for degrees
on the cover of the marked projective line. In the first
Euclidean obstruction, log volume and dimension are divided
by the same scale. In the two-prime lattice problem the
ambient dimension is fixed, and the scale is the logarithm
of the modulus. These scales are not interchangeable.

\section{Polynomial section ranks and specialized heights}
\label{sec:polynomial}
\subsection{The grid and the geometric slope transform}
\label{sec:grid}

Fix an odd prime \(p\), and write \(\ell=\log p\). Let \(L,K\to
\infty\), with \(p\nmid L\) and \(K\) even. At every mesh put
\[
 N=\left\lfloor LK/\ell+\tfrac12\right\rfloor,\qquad
 \pi=p^{1/K},\qquad A^L=1+\pi,\qquad B=1+\pi^2 .
\]
Here \(\pi>0\) in one complex embedding. Choose a place over \(p\)
and the root \(A\) with primitive \(L\)-th root reduction: start with
an unramified local field containing the residue roots, adjoin
\(\pi\), and apply simple-root lifting. In that local field \(\pi\)
is a uniformizer. We work over a number field \(k\) containing these
algebraic numbers, with the chosen place.

For \(a=(i,j)\in\Z^2\) write
\[
 c_a=A^iB^j,\qquad t_i=i\ell/L,\qquad h_j=j/K .
\]
The \(c_a\) are distinct. A relation raised to the \(L\)-th power
would give \((1+\pi)^i(1+\pi^2)^{Lj}=1\). Comparing absolute values
in the real embeddings with \(\pi\) and \(-\pi\) gives \(i=0\),
since \(1+\pi>\lvert1-\pi\rvert\); then \(j=0\). The embeddings
exist by Eisenstein and the parity of \(K\). Also \(c_{a+b}=c_ac_b\).

A profile \(P\) is a bounded nonnegative step function on \(\R\)
with compact support and finitely many steps. Let
\[
 I(P)=\{(i,j): |h_j|<P(t_i)/2\},\qquad
 \mu(P)=\int_{\R} P(t)\,dt,\qquad m=\# I(P).
\]
We fix endpoint conventions; changing them has no effect on the
limits. Rectangle counting gives
\begin{equation}
 \label{eq:counts}
 \frac{m}{N}=\mu(P)+O_P(L^{-1}+K^{-1}),\qquad
 \frac{\#(I(P)\mathbin{\triangle}(I(P)+(r,0)))}{N}
       =O_P(|r|/L+L^{-1}+K^{-1}).
\end{equation}
The same bound with \(|r|\ell/L\) replaced by \(|s|\) holds
for a real translate \(P(t-s)\). Indeed only columns near
the finitely many endpoints can change, and the number of vertical
points in a column is bounded by \(K\|P\|_\infty+1\). Comparison
between real translation and translation by a nearest mesh step
thus costs \(O_P(L^{-1}+K^{-1})\) in normalized row count, uniformly
in the translation.

Let \(T\) be indeterminate and use the standard polynomial coefficient
bundle on \(\mathbf P^1_{k,T}\). At width \(W\), evaluation at
\(Tc_a\) for \(a\in I(P)\) has kernel
\begin{equation}
 \label{eq:ker}
 \mathcal K_W(P)= f_P k(T)[Z]_{<W-m},\qquad
 f_P(Z)=\prod_{a\in I(P)}(Z-Tc_a).
\end{equation}
A nonpositive degree bound denotes the zero space. Monic division
gives the same kernel on the integral polynomial lattice.
We measure geometric degrees over the marked parameter \(U=T^N\),
dividing degree on \(\mathbf P^1_{k,T}\) by \([k(T):k(U)]=N\);
we then normalize both degree and rank by \(N\).
Thus, for a rational plane \(E\), let \(d(E)\) be the degree
of its saturated subbundle divided by \(N^2\), and set
\[
 H_W(P;v)=\sup_{E\subseteq\mathcal K_W(P)}
             \bigl(d(E)+v\dim(E)/N\bigr).
\]

\begin{prop}\label{prop:geom}
Writing \(u=m/N\), one has
\[
 -d(\mathcal K_W(P))=(W/N-u)_+u,
 \qquad H_W(P;v)=(W/N-u)_+(v-u)_+ .
\]
\end{prop}
\begin{proof}
For \(W>m\), homogenized multiplication by \(f_P\) defines
\(\OO(-m)^{W-m}\to\OO^W\). At a finite point it has full
rank by monicity; at infinity it has full rank because the
coefficient of \(Z^0 T^m\) is nonzero and the other coefficients
have smaller \(T\)-degree. It is therefore a subbundle and is the
saturation of \eqref{eq:ker}. A rank-\(s\) subbundle of it has
degree at most \(-ms\), as the determinant maps nontrivially to
a sum of copies of \(\OO(-ms)\). The full kernel has degree
\(-m(W-m)\). Dividing by \(N^2\) bounds the objective, and the
zero space or the full kernel attains it. The case \(W\le m\)
is immediate.
\end{proof}

\subsection{Projected tests in the two orders}
\label{sec:tests}

Use polynomials of \(Y\)-degree \(<W\) and \(X\)-degree \(<V\),
with \(W/N\to w\), \(V/N\to v\). A probe \(Q\) at \(s\) is
a step profile supported in \([s-\delta,s+\delta]\), of positive
mass and height at most \(\delta\). In the first order the test
evaluates at \(X=Tc_b\) for \(b\in I(Q)\) and at
\(Y=Tc_d\) for \(d\in I(P(\cdot-s))\). In the reverse order first
evaluate \(Y=Tc_b\) and use \(X=Tc_d\) with the reflected profile
\(P(s-\cdot)\). A sequence of spaces passes if the image rank,
divided by \(N^2\) and then by \(\mu(Q)\), has mesh limsup bounded
by a function of \(\delta\) tending to zero, uniformly in the
centers and fixed probes. The probe is fixed before the mesh limit.
For subspaces \(E,D\) in a mesh, the directed rank distance
from \(E\) to \(D\) is \(\dim(E/(E\cap D))/N^2\).

\begin{thm}\label{thm:cuts}
In each order the same sequence of spaces passes and contains
every passing sequence up to directed rank distance tending to zero:
\begin{equation}
 \label{eq:diagonal}
 D_N(P)=\left(\prod_{a\in I(P)}(Y-c_aX)\right)
        k(T)[Y,X]_{\deg_Y<W-m,\ \deg_X<V-m}.
\end{equation}
Its normalized rank is \(H_W(P;V/N)\), tending to
\((w-\mu(P))_+(v-\mu(P))_+\).
Maxima of profiles correspond to intersections.
\end{thm}
\begin{proof}
For a base node \(b\) replace the frozen opposite targets in the first
order by \(a+b\) with \(a\in I(P)\). In the second order use \(-a+b\).
The resulting points in both orders lie on the lines \(Y=c_a X\).
Since \(|t_{b_1}-s|\le\delta\), where \(b_1\) is the first coordinate
of \(b\), the row replacement costs at most
\(O_P(N(\delta+L^{-1}+K^{-1}))\) per base node by \eqref{eq:counts}.
The vertical coordinate also shifts, by at most \(\delta/2\);
at each column this changes a bounded interval of vertical indices
by \(O(K\delta+1)\). This contributes the same order of error.
The normalized loss is consequently \(O_P(\mu(Q)\delta)\)
in the mesh limit. Thus \eqref{eq:diagonal} passes.

For the converse, fix a mass \(M>w+v+1\). For each fixed \(\delta>0\)
choose a finite disjoint list of rectangular probes of widths and
heights \(\delta\), with total mass between \(M\) and
\(M+2\delta^2\). The unbounded horizontal axis permits this.
Eventually the list supplies more than \(W+V\) distinct base nodes.
A passing sequence has image rank at most
\(N^2 O_{P,M}(\delta+\varepsilon(\delta))+o(N^2)\) in the combined
moving tests, by subadditivity of rank and the row replacement bound.
Here \(\varepsilon(\delta)\to0\) bounds the frozen tests.
In the exact common kernel for these moving tests,
\(F(c_aX,X)\) vanishes at more than \(W+V\) distinct \(X\)-values
and has degree at most \(W+V-2\), so is zero identically.
In the reverse order use \(F(Y,c_a^{-1}Y)\) instead.
Each linear factor divides \(F\); unique factorization gives their
product. Degrees in each variable are additive under multiplication,
so this kernel is precisely \eqref{eq:diagonal}.
Taking the mesh limsup and then \(\delta\to0\) proves maximality.
The formula for the rank follows from Proposition~\ref{prop:geom}.
The relation for maxima follows from the union of the factor sets.
\end{proof}

\subsection{A local index and a projection estimate}
\label{sec:local}

Use the Gauss valuation above \(p\) with \(T\) a unit of
transcendental residue. Normalize \(\ord_p(\pi)=1/K\).
Consider two intervals of length less than \(\ell\), the second
a translate of the first by \(\ell\). For profiles \(P,Q\)
supported respectively in these intervals, let \(r_i,s_i\) be
the sample counts of their columns at \(i,i+L\).
Different first indices modulo \(L\) give different residue centers.
Within one column all differences have valuation at least \(2/K\);
between its paired columns the valuation is exactly \(1/K\) since
\[
 (1+\pi)(1+\pi^2)^{j'-j}-1\equiv\pi\pmod{\pi^2}.
\]
These statements hold for negative indices because the bases are units.

\begin{prop}\label{prop:index}
For \(W\) at least the number of nodes of the union, the normalized
log index of the joint image in the product of the separate
images, at the chosen place, is
\[
 \frac{\log p}{KN}\sum_i r_i s_i
   \ \longrightarrow\ (\log p)\int P(t)Q(t+\ell)\,dt .
\]
Here each unit of uniformizer length contributes \((\log p)/K\)
before dividing by \(N\).
\end{prop}
\begin{proof}
For any integral node set, division by its monic node polynomial
shows that the evaluation image for sufficiently large width is
the image of the square Vandermonde matrix. Taking the ratio of
the joint determinant and the separate determinants leaves precisely
the cross differences. Only the paired columns contribute to the
valuation. The limit follows by rectangle counting since
\(r_i=KP(t_i)+O(1)\), \(s_i=KQ(t_i+\ell)+O(1)\), and
\(N\sim LK/\ell\).
\end{proof}

\begin{lem}\label{lem:projection}
Let two groups of \(r,s\) nodes be in one residue disc over a
discrete valuation ring with uniformizer \(\pi\).
Assume their cross differences have uniformizer order exactly one.
In the polynomial coefficient lattice, reduce the two monic
vanishing submodules modulo \(\pi^D\), where \(D\ge r+s\), and
intersect the reductions. Modulo \(\pi^b\), for \(0<b\le D\), this
intersection lies in the reduced monic vanishing submodule on
any \(d\le r+s-b\) nodes in the disc. If \(b>r+s\) no
conditions are asserted.
\end{lem}
\begin{proof}
Choose a lift \(c\) of the residue center and substitute
\(Z=c+\pi X\). Rescale the two monic node polynomials by
\(\pi^{-r}\) and \(\pi^{-s}\). Their reductions have disjoint
root sets, hence are comaximal modulo \(\pi^D\). The substituted
polynomial of a member of the intersection is divisible by both,
hence by their product. Modulo \(\pi^{r+s}\) its degree is
less than \(r+s\), because its degree-\(j\) coefficient is divisible
by \(\pi^j\). Monic division then shows that the whole substituted
polynomial is zero modulo \(\pi^{r+s}\).
For the desired node polynomial of degree \(d\), the rescaled
monic division has zero remainder modulo \(\pi^{r+s}\).
Returning to \(Z-c\), its remainder coefficients of degree
\(j<d\) are divisible by \(\pi^{r+s-j}\), hence by \(\pi^b\).
A remainder of zero after reduction gives membership in the
reduced vanishing submodule, also in bounded degree, by monic
division. Estimates on distinct residue discs combine because
their monic node polynomials are comaximal.
\end{proof}

\subsection{Specialization and arithmetic degree}
\label{sec:height}

For the arithmetic degree convention see \cite[\S 1]{BC}. Over a
number field, use the standard Euclidean coefficient norm at
infinity and the coefficient maximum norm at finite places,
with absolute field-degree weights. Write \(\widehat\deg E\)
for the degree of the saturated subspace with these metrics,
before rank normalization, and \(h\) for absolute logarithmic
Weil height.

\begin{lem}\label{lem:height}
Let \(a_1,\ldots,a_m\) be algebraic numbers and put
\(f(Z)=\prod_{i=1}^m(Z-a_i)\). For every rank-\(s\) subspace
\(E\) of the bounded-degree polynomials divisible by \(f\),
\[
 -\widehat\deg E\ge s\sum_{i=1}^m h(a_i).
\]
\end{lem}
\begin{proof}
Choose a basis of the multiplier space with distinct increasing
degrees by elimination, and let \(\Delta\ne0\) be the corresponding
pivot minor, the product of the leading coefficients.
At a finite place the exterior norm of its multiplied basis
is the original exterior norm times \(\|f\|_{\mathrm{Gauss}}^s\):
after dividing \(f\) by a coefficient of maximal norm,
multiplication is injective on the residue polynomial ring, so it
takes a primitive integral basis to one with independent reductions.
The original norm is at least \(|\Delta|\), and Gauss
multiplicativity gives \(\|f\|_{\mathrm{Gauss}}=\prod_i\max(1,|a_i|)\).

At an infinite place apply Gram--Schmidt to the multiplied
basis in order of increasing degree. Each residual is still
divisible by \(f\) and keeps its leading coefficient. Its
coefficient norm equals the circle \(L^2\) norm, bounded below
by its geometric mean there. Jensen's formula bounds that mean
below by the modulus of its leading coefficient times
\(\prod_i\max(1,|a_i|)\), since it contains the indicated roots.
Multiplying the bounds gives the same inequality for the exterior
norm as at the finite places. Summing logarithms over all places
cancels the contribution of the single algebraic number
\(\Delta\) by the product formula. This proves the assertion.
\end{proof}

\begin{thm}\label{thm:failure}
At each mesh replace \(T\) by an arbitrary nonzero algebraic
number \(\tau\), allowed to vary with the mesh. The largest
limiting projected-test ranks of Theorem~\ref{thm:cuts} do not
change. But for every profile \(P\) of positive area the
arithmetic transform
\[
 \sup_{E\subseteq\mathcal K_W(P)_\tau}
   \left(\frac{\widehat\deg E}{N}+ v\frac{\dim E}{N}\right)
\]
is eventually zero at each fixed finite tilt \(v\), uniformly
in \(\tau\). In particular, if \(w,v>\mu(P)\), the arithmetic
transform is strictly smaller than the limiting projected-test rank.
\end{thm}
\begin{proof}
The rank argument used only distinctness of the nodes, multiplication
of the characters, and a common nonzero scale; it works verbatim.
For the height lower bound, a \(j,-j\) pair in one column satisfies
\[
 h(\tau A^i B^j)+h(\tau A^i B^{-j})\ \ge\ h(B^{2j})=2j h(B).
\]
Also
\[
 h(B)\ge K^{-1}\log
 \left|\operatorname{Norm}_{\Q(\pi)/\Q}(1+\pi^2)\right|
 =\frac{2}{K}\log|1-(-1)^{K/2}p|
 \ge\frac{2\log(p-1)}K .
\]
For the equality, the images of \(\pi^2\) are the roots of
\(X^{K/2}-p\), each counted twice. The height bound follows
by bounding the archimedean sum of logarithms below by the
logarithm of the norm. Any positive-area step profile has a
positive-length interval of height bounded below; hence there
are \(\gg_P L\) columns with pairs for \(1\le j\le c_PK\).
Summing over these pairs shows that \(\sum h(\tau c_a)\gg_{P,p} LK\),
independently of \(\tau\). Lemma~\ref{lem:height} now makes the
objective negative on every nonzero subspace for sufficiently
fine meshes. The zero space attains zero.
\end{proof}

If \(\tau\) is a unit at the chosen place above \(p\), the local
index and projection proof are also unchanged, using flat base
extension and powers of the same \(\pi\). Thus the discrepancy
can persist even when the local data, and not only the generic ranks,
are retained.

\subsection{A two-band incompatibility}

There is also a numerical obstruction that does not specify the
arithmetic metric. Suppose a degree rule retains the rank formula
of Theorem~\ref{thm:cuts} and recovers the kernel cost by taking
\(\lim_{v\to\infty}((w-\mu(P))v-H_W(P;v))\) in the limiting
model. It must give \(h_w(P)=(w-\mu(P))\mu(P)\) for
\(w>\mu(P)\). Suppose further that the added slot has the affine
cost \(w\mu(Q)+\lim_{z\to\infty}(h_z(Q)-z\mu(Q))\), and that
adding a disjoint paired band subtracts at least the index of
Proposition~\ref{prop:index}. These are constant-weight analogues
of the additional degree rules in \cite[(9.33), (9.42), (10.45)]{RH};
the assumptions here are stated separately.

For two unit-height intervals of length \(l\) at distance
\(\ell\) by translation, these rules give
\[
 2l(w-2l)\le 2l(w-l)-l\log p\qquad(w>2l).
\]
This is impossible for \(0<2l<\log p\).
Thus even an alternative metric cannot keep the full rank formula
and implement that degree saving with those recovery rules.
Neither this implication nor the specialization result rules out
a model with different ranks, metrics and recovery rules.
In particular the arguments make no claim about a common
arithmetic system across varying primes.

\section{Euclidean obstructions to simultaneous approximation}
\label{sec:euclidean}

The height estimate of the preceding section is specific to
the chosen interpolation nodes. Here we turn to obstructions
that do not require polynomial evaluation. The projection
inequality is the classical simplex bound for Grassmannian
packings \cite[\S 5]{CHS}; the associated half-rank isoclinic
configurations are studied in \cite{FGI}. We pass from projection
traces to lattice volumes, retaining the integral pairwise indices.
\subsection{A pairwise covolume formula}

For a lattice \(A\) in a real Euclidean space, set
\(h(A)=\log\covol(A)\), with covolume measured in its real span
and \(h(0)=0\).
A lattice \(L\) is \emph{stable} if \(h(L)=0\) and
\(h(A)\ge0\) for every sublattice \(A\) \cite{SW}.
A sublattice is saturated if it equals the intersection of its
real span with \(L\).

\begin{lem}\label{lem:angle}
Let \(A,B\) be saturated sublattices of a Euclidean lattice.
List the positive principal angles \(\theta_\nu\) between their
spans after removing the common subspace. Then
\[
 h(A)+h(B)
 =h(A+B)+h(A\cap B)-\sum_\nu\log\sin\theta_\nu .
\]
Here \(A+B\) denotes the actual sum, not its saturation.
\end{lem}
\begin{proof}
The common lattice \(A\cap B\) is primitive in both factors.
Extend a basis of it in each factor and project the added
vectors off the common real span. In the remaining space the
two projected spans meet trivially. The wedge volume of their
concatenated bases is the product of their individual volumes
times \(\prod\sin\theta_\nu\), by an orthonormal principal-vector
decomposition. Restoring the common basis gives the formula.
The projected bases need not have the same size; extra
directions in the larger span contribute no angle factor.
\end{proof}

\subsection{Half-rank sublattices and equality}

The leading constant \(\frac r4\log\frac{2(k-1)}{k}\) in
Theorem~\ref{thm:mean} matches the general-\(k\) uniform
archimedean floor established in \cite[Theorem~23]{BakerUniform};
the form below retains the integral pairwise indices \(I_{ij}\)
and explicit quadratic remainders.

\begin{thm}\label{thm:mean}
Let \(L\) be unimodular of rank \(2r\), \(r\ge1\), and let
\(A_1,\ldots,A_k\) be rank-\(r\) sublattices whose real spans
are pairwise complementary, with \(k\ge2\).
Let \(P_i\) be the orthogonal projections and set
\[
 b=\frac{k-2}{2(k-1)},\qquad
 x_{ij\nu}=\cos^2\theta_{ij\nu},\qquad
 I_{ij}=[L:A_i+A_j].
\]
Use a bar for the average over unordered pairs, or over the
pairs and all \(r\) angles when angles are present. Then
\begin{align}
 \frac1k\sum_i h(A_i)
 \ \ge\ &
 \frac r4\log\frac{2(k-1)}k
 +\frac12\overline{\log I_{ij}}\notag\\
 &+\frac{\|\sum_iP_i-(k/2)\mathrm{Id}\|_{\mathrm{HS}}^2}
         {8\binom{k}{2}(1-b)}
 +\frac r8\overline{(x_{ij\nu}-b)^2}.
 \label{eq:remainder}
\end{align}
\end{thm}
\begin{proof}
For complementary spans the wedge formula of
Lemma~\ref{lem:angle} applies without a saturation hypothesis,
as there is no common basis. Unimodularity gives
\[
 h(A_i)+h(A_j)=\log I_{ij}
                  -\tfrac12\sum_\nu\log(1-x_{ij\nu}).
\]
The average of the left side is twice the mean of the costs.
Put \(S=\sum_iP_i\). Using \(\tr S=kr\),
\(\tr(P_iP_j)=\sum_\nu x_{ij\nu}\), and \(P_i^2=P_i\) gives
\[
 \overline{x_{ij\nu}}-b
   =\frac{\|S-(k/2)\mathrm{Id}\|_{\mathrm{HS}}^2}
          {2r\binom{k}{2}}.
\]
The second derivative of \(f(x)=-\log(1-x)\) is at least one
for \(0\le x<1\). Hence
\(f(x)\ge f(b)+(x-b)/(1-b)+(x-b)^2/2\).
Averaging proves \eqref{eq:remainder}.
\end{proof}

Write \(\alpha=(2/\sqrt3)^{1/2}\), and let \(T\) be the
area-one triangular lattice with a basis of vectors of
length \(\alpha\) making angle \(\pi/3\). The following sharp
\(k=3\) floor and hexagonal-tensor equality characterization
are the unimodular special case of Baker's diamond inequality
\cite[Theorem~7]{BakerUniform}.

\begin{thm}\label{thm:equality}
For \(k=3\) the sharp lower bound for either the mean or the
maximum is \(r\log\alpha\). If equality holds for either,
then, identifying \(L\) as a group with \(M\oplus M\) for a
unimodular rank-\(r\) Euclidean lattice \(M\), the squared
norm is
\begin{equation}
 \label{eq:triangular}
 \alpha^2\bigl(\|x\|_M^2+\|y\|_M^2+\langle x,y\rangle_M\bigr).
\end{equation}
The three sublattices are \((x,0),(0,y),(x,-x)\),
respectively. Equivalently, the ambient lattice factors as
\(M\otimes T\) with its tensor metric. Conversely each such
triple attains equality. If \(L\) is stable, \(M\) is stable.
\end{thm}
\begin{proof}
At equality in the leading term of \eqref{eq:remainder},
all three pairwise indices are one and all principal angles
are \(\pi/3\). The pairwise volume identities give
\(h(A_i)=r\log\alpha\) individually. Equality for the
maximum implies equality for the mean.

Write \(U,V\) for the first two spans. Their isoclinicity
identifies them by an isometry so that their cross inner
product is \(\frac12\langle x,y\rangle\) in a common Euclidean
coordinate space. Every \(z\) in the third span has a unique
expression \(x+y\) in this decomposition. Orthogonal
projection of \(z\) onto \(U^\perp\) has norm
\((\sqrt3/2)\|z\|\) by the isoclinicity of the first and third
spans. It is also the projection of \(y\), of norm
\((\sqrt3/2)\|y\|\). Exchanging \(U,V\) gives
\(\|x\|=\|y\|=\|z\|\). The cross inner product formula now
implies \(\langle x,y\rangle=-\|x\|^2\), so \(y=-x\) in the
identified coordinates.

Since \(L=A_1\oplus A_2\) and \(A_3\) is complementary to
either factor over \(\Z\), both oblique projections from
\(A_3\) are lattice isomorphisms. The two coordinate copies
of \(A_1,A_2\) therefore agree. Rescale their common
metric by the factor \(\alpha^{-1}\) on lengths to obtain
\(M\), which is unimodular by the individual volume formula.
This gives \eqref{eq:triangular}. Conversely the Gram matrix
in \eqref{eq:triangular} gives ambient covolume one and
covolume \(\alpha^r\) on all three factors. If \(L\) is
stable, then any lattice \(B\subseteq M\) satisfies
\(\covol(B\otimes T)=\covol(B)^2\ge1\).
\end{proof}

The sharp example \(M=\Z^r\) in the standard metric is stable:
\(T\) is stable (its shortest length is \(\alpha>1\)), and
orthogonal sums of stable lattices are stable. For the latter
assertion project a sublattice onto the first factor and use
the multiplicative covolume formula with the kernel in the
other factor. The projected lattice lies in the first factor,
so the two covolumes in the product are at least one.

\subsection{Asymptotically complementary triples}

\begin{cor}\label{cor:approx}
Let \(N\to\infty\) and let \(L_N\) be Euclidean lattices
with \(\rk L_N=wN+o(N)\), \(w>0\). Assume a uniform lower
bound \(h(B)\ge-o(N)\) on saturated sublattices of \(L_N\).
If three sublattices \(A_{i,N}\) have ranks \(wN/2+o(N)\)
and pairwise intersection ranks \(o(N)\), then
\[
 \liminf_{N\to\infty}\frac{1}{N}\max_i h(A_{i,N})
       \ge\frac w4\log(2/\sqrt3).
\]
\end{cor}
\begin{proof}
Saturation only decreases cost and preserves the ranks in the
hypotheses. Put \(n=\rk L_N\). Cauchy--Schwarz on the
eigenvalues of \(\sum_iP_i\) shows that some pair has
\(\tr(P_iP_j)\ge n/8-o(n)\).
Removing the \(o(n)\) zero angles leaves \(n/2+o(n)\)
angles of mean squared cosine at least \(1/4-o(1)\).
The actual sum has cost at least that of its saturation.
Using the lower bounds for the sum and the intersection in
Lemma~\ref{lem:angle}, followed by Jensen's inequality for
\(-\log(1-x)\), gives a sum of the two costs at least
\((n/4)\log(4/3)-o(N)\). At least one of the two costs is
at least half that amount.
\end{proof}

In particular a family of kernels of three disjoint
half-width restrictions cannot have simultaneous approximants
of cost \(o(N)\) if the approximants live in such lattices
and preserve ranks and intersections up to \(o(N)\).
This is a one-axis obstruction; it needs no tensor comparison.
It does not apply when the logarithmic size has an independent
normalization. For example, replacing \(h/N\) by \(h/(ND_N)\)
with \(D_N\to\infty\) makes the sharp examples above cost
\(o(1)\) in the new units.

\subsection{Coordinate proximity in the standard metric}

For closely parallel quantitative rank-distance stability and
tensor-rigidity theorems on Hermitian lattices, see
Baker~\cite{BakerHarper}. Here we record an elementary
Cauchy--Binet proximity estimate specific to the standard
integer metric on \(\Z^m\).

For subspaces \(U,V\) in a common vector space set
\(d(U,V)=\dim U+\dim V-2\dim(U\cap V)\).
For a rational subspace of a standard Euclidean integer
lattice write \(h(U)\) for the log covolume of its saturation.

\begin{lem}\label{lem:coord}
Every rational \(U\subseteq\R^m\) of rank \(r\) admits a
coordinate \(r\)-plane \(C\) such that
\[
 d(U,C)\le \frac{4h(U)}{\log 2}.
\]
\end{lem}
\begin{proof}
Take an integral basis matrix of \(U\cap\Z^m\) and choose
\(r\) independent rows to define \(C\). If the remaining
rows have rank \(j\), pick \(j\) independent ones among
them. Each subset of these \(j\) rows is independent and
extends to a basis using only chosen coordinate rows.
The resulting \(2^j\) maximal minors are distinct and
nonzero integers, so Cauchy--Binet bounds the squared
covolume below by \(2^j\). Projection off \(C\) has rank
\(j\) on \(U\), hence \(d(U,C)=2j\).
\end{proof}

\begin{prop}\label{prop:rectangle}
Let \(E=\R^m\), \(F=\R^n\) and give them and \(E\otimes F\)
the standard integer metrics. Let \(A\subseteq E\),
\(B\subseteq F\), and \(S\subseteq E\otimes F\) be rational
subspaces. Write \(d_A=\operatorname{codim}_E A\),
\(d_B=\operatorname{codim}_F B\) and
\[
 J=\dim S-\dim(S\cap(A\otimes F))-\dim(S\cap(E\otimes B))
       +\dim(S\cap(A\otimes B)).
\]
Then \(0\le J\le d_A d_B+\varepsilon\), where
\[
 \varepsilon=\frac{16h(S)+8n h(A)+8m h(B)}{\log2}.
\]
Consequently if \(m,n=O(N)\), \(h(S)=o(N^2)\), and
\(h(A),h(B)=o(N)\), the upper error is \(o(N^2)\).
\end{prop}
\begin{proof}
The two cylinder intersections inside \(S\) intersect
in \(S\cap(A\otimes B)\), so \(J\) is the codimension
of their sum in \(S\). This proves nonnegativity.
Replace \(S,A,B\) by the coordinate planes of
Lemma~\ref{lem:coord}, of the same dimensions.
For coordinate planes the alternating sum counts exactly
the selected coordinate tensors whose two indices are
both removed. Thus it is at most \(d_A d_B\).
In general changing any input of a dimension of intersection
changes that dimension by at most its rank distance.
In a tensor cylinder the corresponding distance is bounded
by the axis distance times the rank of the opposite axis.
The total error is bounded by four times the distance for
\(S\), twice that for \(A\) times \(n\), and twice that for
\(B\) times \(m\). Substitution gives the stated bound.
\end{proof}

For a width calculus in which intersecting with the two
cylinders separately and together subtracts the corresponding
widths, Proposition~\ref{prop:rectangle} bounds the resulting
mixed rank increment by the area of its width rectangle in
the limit. It does not assert such subtraction from
commuting inclusions alone. Both this corollary and the
three-kernel obstruction depend on metric and normalization
hypotheses additional to those in \cite{RH}.

For example, consider a symmetric nonnegative limiting rank function
\(R(x,y)\). If \(R(a,a)=a^2/2\) for some \(a>0\), the upper
rectangle bound on \([a/2,a]^2\) forces
\[
 R(a,a/2)\ge\frac{a^2}{8}+\frac12 R(a/2,a/2).
\]
Thus a model with zero rank at the mixed corner and these
anchor values cannot satisfy the stated low-cost approximation
and subtraction assumptions.

\section{Congruence relations and common rational realizations}
\label{sec:transport}

We now keep the local equations but vary the depth to which
they are imposed. The fixed-depth cost and the minimum
compatible rank are not the same invariant. Here normalizations
are ordinary log covolumes in fixed ambient dimension.
\subsection{Prescribed reductions}

Fix distinct primes \(p,q\) and positive integers \(a,b\), and set
\[
 P=p^a,\qquad Q=q^b,\qquad M=\min(P,Q),\qquad
 \Delta=A-B,\qquad t=\rk_{\Q}\Delta .
\]
Here \(P,Q\) denote moduli. For an integer matrix \(U\) and a
positive integer \(m\), let
\[
 \Gamma_m(U)=\{(x,Ux):x\in(\Z/m\Z)^d\}.
\]
Call a sublattice \(L\subseteq\Z^d\oplus\Z^d\)
\emph{admissible} for \((P,Q)\) if its two images modulo \(P\)
and \(Q\) are exactly \(\Gamma_P(A)\) and \(\Gamma_Q(B)\).
Thus admissibility requires both the congruence equations and
surjectivity on each input. There is no saturation requirement.
For a sublattice, \(h(L)=\log\covol(L)\) measures the covolume
in its real span. In particular a finite-index modification
of a lattice in a fixed span contributes its own log index.

\subsection{The cost at each intermediate rank}
\label{sec:cost}

\begin{thm}\label{thm:cost}
For \(0\le e\le t\), admissible lattices of rank \(d+e\) exist.
If \(H_e(P,Q)\) is the infimum of their log covolumes, there
is a constant \(C=C(A,B,d)\) such that
\begin{equation}\label{eq:cost}
 (t+e)\log M-C
 \le H_e(P,Q)
 \le (t-e)\log(P+Q)+e\log(PQ)+C .
\end{equation}
The lower bound holds already for lattices satisfying the
two congruence inclusions, without full local input. Thus
if \(\log P=D+O(1)\) and \(\log Q=D+O(1)\) as \(D\to\infty\),
then \(H_e(P,Q)=(t+e)D+O(1)\).
\end{thm}

\begin{proof}
The change of coordinates \((x,y)\mapsto(x,z=y-Bx)\) is
an integral automorphism. It and its inverse have fixed
operator norms, so they change log covolume by a bounded
amount, uniformly in the moduli and in the rank. In the new
coordinates the congruences are
\begin{equation}\label{eq:cong}
 z\equiv\Delta x\pmod P,\qquad z\equiv0\pmod Q .
\end{equation}

For the lower bound let \(Z\) be the image of the lattice by
projection onto \(z\), with rank \(k\), and let \(K\) be the
kernel, considered as a sublattice of the \(x\)-axis.
Since \(Z\subseteq Q\Z^d\), its covolume is at least \(Q^k\).
The rank of \(\Delta K\) is \(j\ge t+e-k\) and
\(\Delta K\subseteq P\Z^d\). Consequently
\[
 \covol(K)\ge P^j \max(1,\|\Delta\|)^{-j}.
\]
Indeed, project off the kernel of \(\Delta\) on the real span
of \(K\) and apply the operator norm bound to the remaining
\(j\)-dimensional volume. The kernel lattice has covolume
at least one. For the projection onto \(z\), the same
determinant argument, using that orthogonal coordinate
projection has norm at most one, gives
\(\covol(L)\ge\covol(K)\covol(Z)\) in the changed metric.
The lower bound follows from \(j+k\ge t+e\).
These arguments use that any rank-\(s\) sublattice of
\(\Z^d\) has covolume at least one, by its nonzero integral
maximal minors.

For the upper bound use fixed integral changes of basis on
\(x,z\) to put \(\Delta\) in Smith form. Their costs in our
estimates are again bounded independently of \(P,Q\).
In each of the \(d-t\) zero directions take \(z_i=0\) with
\(x_i\) arbitrary. In \(t-e\) of the nonzero directions, with
Smith coefficient \(s_i\), use the line generated by
\((P+Q,s_iQ)\). This satisfies \eqref{eq:cong}, has full
input modulo either modulus since \(P+Q\) is prime to both,
and has length at most \(C_i(P+Q)\) for a fixed \(C_i\).
In the other \(e\) directions take the full lattice of
solutions to \eqref{eq:cong}. It has index \(PQ\) in the
coordinate plane because the map to
\(\Z/P\Z\oplus\Z/Q\Z\), given by
\((x_i,z_i)\mapsto(z_i-s_i x_i,z_i)\), is onto by varying
\(z_i\) alone. For any input the required output exists by
the Chinese remainder theorem. The orthogonal direct sum
gives the claimed cost and the stipulated local images.
\end{proof}

\subsection{A common span and its least rank}
\label{sec:span}

A common-span system consists of admissible lattices
\(L_{a,b}\) for a set of pairs with \(a,b\) simultaneously
unbounded, all with the same rational span.
A nested system with transition inclusions is in particular
a common-span system if its rank is fixed. Conversely, in
the construction below the natural transition maps are
inclusions of full-rank lattices in one identified rational
space.

Let \(G_A,G_B\subseteq\Q^{2d}\) be the rational graphs and
let \(V_0=G_A+G_B\). Thus
\[
 V_0=\{(x,Bx+z):x\in\Q^d,\ z\in\im\Delta\},
 \qquad \dim_{\Q}V_0=d+t.
\]

\begin{thm}\label{thm:common}
The rational span of every common-span system contains
\(V_0\). In particular all ranks \(d+e\) with \(e<t\) are
impossible for such systems, even though Theorem~\ref{thm:cost}
gives admissible lattices at every finite pair of depths.

Put \(\Lambda=V_0\cap\Z^{2d}\). The lattice
\begin{equation}\label{eq:nested}
 L^0_{a,b}=\{(x,y)\in\Lambda:y\equiv Ax\pmod{p^a},
                                      \ y\equiv Bx\pmod{q^b}\}
\end{equation}
is admissible, of rank \(d+t\). These lattices are nested as
both depths increase, and
\begin{equation}\label{eq:index}
 [\Lambda:L^0_{a,b}]=(p^a q^b)^t .
\end{equation}
For deeper moduli their images on every shallower pair are
the prescribed graphs.
\end{thm}

\begin{proof}
Let \(V\) be a common rational span. For a standard coordinate
vector \(u\) of the input, full input at \(p^a\) supplies
an integral vector in \(V\) congruent to \((u,Au)\)
modulo \(p^a\). As \(a\to\infty\), the vectors converge
\(p\)-adically to \((u,Au)\), which lies in the closed
linear space \(V\otimes_{\Q}\Q_p\). Since the vector is
rational and the equations defining \(V\) are rational,
it lies in \(V\). The same argument at \(q\) puts
\((u,Bu)\) in \(V\), proving the lower rank assertion.

For the construction, write
\(W=\im\Delta\cap\Z^d\). It is primitive: if a nonzero
integer multiple of an integral vector lies in \(W\), so
does the vector. In coordinates \((x,z=y-Bx)\),
\(\Lambda=\Z^d\oplus W\), and \eqref{eq:nested} is the
kernel of the map
\[
 (x,z)\longmapsto
 (z-\Delta x\bmod p^aW, z\bmod q^bW)
       \quad\text{to } W/p^aW\oplus W/q^bW.
\]
Primitivity identifies these reductions with those of the
ordinary ambient congruences. The map is onto by varying
\(z\) alone, so its target has order \((p^a q^b)^t\),
proving \eqref{eq:index}. For every integral input \(x\)
there is a \(z\) with the prescribed residues, again by
the Chinese remainder theorem in \(W\). This gives
admissibility and, by reduction, all the asserted images at
shallower depths. Nestedness follows directly from the
defining congruences.
\end{proof}

There is an exact cost statement at the least compatible rank.
Any admissible lattice in a common-span system of that rank must
have span \(V_0\), and so is contained in \(L^0_{a,b}\).
The same-rank containment and \eqref{eq:index} give
\[
 h(L)\ge h(\Lambda)+t\log(PQ)
\]
with equality only for \(L=L^0_{a,b}\). This uses no choice
of interpolating coefficients.

\subsection{A unipotent example and the distinction between limits}

Take \(d=2r\), with inputs \((x,y)\) where \(x,y\in\Z^r\).
Let \(A(x,y)=(x+y,y)\) and \(B(x,y)=(x,y)\).
The difference has rank \(r\). Theorem~\ref{thm:cost}
gives cost \((r+e)D+O(1)\) at every rank \(2r+e\),
\(0\le e\le r\). At rank \(2r\), one can take the rational
upper shear with coefficient \(Q/(P+Q)\). Its two finite
readings are the upper shear of coefficient one at \(p\)
and the identity at \(q\). Reducing these finite graph
images to shorter windows is compatible. But no choice of these
rank-\(2r\) representatives has a common rational span on
a cofinal family of pairs.

At the least compatible rank \(3r\), use coordinates
\((x,y,z)\) for the endpoints \((x,y)\), \((x+z,y)\).
The nested lattice is given exactly by
\[
 z\equiv y\pmod{p^a},\qquad z\equiv0\pmod{q^b}.
\]
It fills both prescribed graphs upon reduction, even though
its generic span is a larger relation, not the graph of
a map. Thus the limits of the finite images do not determine
the rank of a common rational realization.

The same arguments apply to other prescribed integral matrices
with the stated metrics. They do not give intrinsic relations
between different residue characteristics, a global
Frobenius action, or descent from a choice of local
frames. In particular the bounded errors in
Theorem~\ref{thm:cost} concern fixed matrices and fixed
dimension, not varying arithmetic approximation schemes.

\subsection{A finite set of primes}
\label{subsec:many}

The common-span conclusion is not a pairwise criterion. Fix
distinct primes \(p_1,\ldots,p_s\), integral \(d\)-by-\(d\)
matrices \(A_1,\ldots,A_s\), and graph subspaces \(G_i\)
of \(\Q^{2d}\). Put
\begin{equation}\label{eq:spread}
 W_{\Q}=\sum_{i=1}^{s}\im_{\Q}(A_i-A_1),\qquad
 t_*=\dim_{\Q}W_{\Q},\qquad
 V_* = G_1+(0\times W_{\Q}).
\end{equation}
The modulus at the \(i\)-th prime is \(P_i=p_i^{a_i}\).
All depths are to tend to infinity.

There are two natural local conditions for a lattice \(L\):
its image can be required to equal \(\Gamma_{P_i}(A_i)\), or
to be contained in that graph with small input deficit.
For the latter condition let \(J_i\subseteq (\Z/P_i\Z)^d\)
be the input image. Its deficit in uniformizer units is
\(\delta_i=\log_{p_i}[(\Z/P_i\Z)^d:J_i]\).
This number is an integer; it can grow with the modulus.

\begin{thm}[Common-span criterion at finitely many primes]
\label{thm:many}
Suppose lattices in one rational space \(V\) satisfy the graph
inclusions at a cofinal sequence of depth vectors, with
\(\delta_i=o(a_i)\) at each place. Then \(V\supseteq V_*\).
Conversely, inside \(\Lambda_*=V_*\cap\Z^{2d}\), the full
congruence lattices
\[
 L_{\mathbf a}=\{(x,y)\in\Lambda_*:
            y\equiv A_i x\pmod {P_i}\text{ for every }i\}
\]
have full input, are nested under increasing depths, and satisfy
\[
 \rk L_{\mathbf a}=d+t_*,\qquad
 [\Lambda_*:L_{\mathbf a}]=\prod_i P_i^{t_*}.
\]
At the least possible compatible rank \(d+t_*\) these are
exactly the minimum-covolume representatives in the common span.
Their literal intersection over all depths is the graph of
\(A_1\) on the integral common equalizer
\(\bigcap_i\ker(A_i-A_1)\cap\Z^d\).
\end{thm}

\begin{proof}
Because the finite quotient by \(J_i\) has order
\(p_i^{\delta_i}\), the image \(J_i\) contains
\(p_i^{\delta_i}(\Z/P_i\Z)^d\). For a coordinate input \(u\),
choose a lattice vector congruent to
\(p_i^{\delta_i}(u,A_i u)\) modulo \(p_i^{a_i}\).
Divide by \(p_i^{\delta_i}\) in \(V\).
The resulting vectors approach \((u,A_i u)\) \(p_i\)-adically,
since \(a_i-\delta_i\to\infty\). As in the two-prime proof,
rationality of the equations for \(V\) implies
\(G_i\subseteq V\). Their sum is \(V_*\).

For the converse, set \(W=W_{\Q}\cap\Z^d\), a primitive
sublattice. In coordinates \(z=y-A_1x\) the ambient
\(\Lambda_*\) becomes \(\Z^d\oplus W\), and the congruence
lattice is the kernel of
\[
 (x,z)\longmapsto
 \bigl(z-(A_i-A_1)x\bmod P_i W\bigr)_{i=1}^s .
\]
Each term is defined over \(W\); primitivity gives the original
modular conditions in \(\Z^d\). The map is onto by varying
\(z\) alone, using the Chinese remainder theorem on \(W\).
Its target has order \(\prod_i P_i^{t_*}\), and every integral
input \(x\) can be completed to a solution by the same argument.
At minimum rank any competing common span is \(V_*\), and
every relation in that span satisfying the graph inclusions is
a sublattice of the full congruence lattice. This proves the
cost assertion. Finally an integral congruence to all powers of
one prime is an equality over \(\Z\); applying this to every
prime proves the intersection statement.
\end{proof}

\subsection{An exact defect formula for a fixed span}
\label{subsec:smith}

There is a finite test for how far a specified span is from
supporting the given local graphs. It also shows precisely where
saturation is needed in a comparison of integral lattices.

Let \(V\subseteq\Q^{2d}\) have dimension \(r\), put
\(\Lambda_V=V\cap\Z^{2d}\), and take an integral basis
of the annihilator of \(V\) in the dual lattice. Run these
basis rows together as a matrix \(C=(C_x\ C_y)\).
For each prime put \(M_i=C_x+C_yA_i\).
Write \(s_{ij}\) for the nonzero integer Smith factors
of \(M_i\), with multiplicity.

\begin{prop}[Input defects and indices in an arbitrary span]
\label{prop:smith}
For any integral lattice in \(V\) satisfying all the graph
inclusions through depths \(a_i\), its input deficit at the
\(i\)-th prime is at least
\begin{equation}\label{eq:defect}
 \delta_i(V,a_i)=
 \sum_j\bigl(a_i-\ord_{p_i}(s_{ij})\bigr)_+.
\end{equation}
The full congruence lattice in \(\Lambda_V\) attains each
of these lower bounds simultaneously. Its index is
\begin{equation}\label{eq:genindex}
 [\Lambda_V:L_{\mathbf a}^{V}]
 =\prod_i p_i^{,a_i(r-d)+\delta_i(V,a_i)} .
\end{equation}
In particular the input deficit in a fixed span grows
as \(a_i\rk_{\Q} M_i+O(1)\). A nonzero residual
annihilator does not give a defect of sublinear size.
\end{prop}

\begin{proof}
Every possible input modulo \(p_i^{a_i}\) satisfies
\(M_i x=0\) there, by applying the annihilator to the graph
congruence. Smith reduction computes the quotient by this
kernel and gives \eqref{eq:defect}. This lower bound does
not require saturation of the competing lattice.

For attainment, the chosen annihilator is primitive in the
dual lattice. Choose a basis extending it. In the corresponding
coordinates \(C\) is a projection onto \(2d-r\) coordinates
and \(\Lambda_V\) is its integral kernel. Consequently the
reduction of \(\Lambda_V\) modulo every \(P_i\) is the
kernel of the reduced \(C\), of cardinality \(P_i^r\).
Its intersection with the prescribed graph is exactly
\(\{(x,A_ix):M_ix=0\}\), of cardinality
\(p_i^{a_id-\delta_i(V,a_i)}\). The Chinese remainder theorem in
the free lattice \(\Lambda_V\) says that any tuple of these
local solutions lifts to one integral vector. This proves
simultaneous attainment and gives the index as the product
of the ratios of the two cardinalities.
\end{proof}

For the minimum compatible span \(V_*\) all the matrices
\(M_i\) are zero; formula \eqref{eq:genindex} then reads
\(\prod_i P_i^{t_*}\), as in Theorem~\ref{thm:many}.
For a rank-\(d\) rational graph whose matrix differs from the
prescribed one, \eqref{eq:defect} quantifies the failure of
full input by the ranks and local elementary divisors of the
residual equations. The constants in this diagnostic refer
to one fixed rational span. If the span varies with depth,
its Smith factors may grow with the moduli and there is no
contradiction to the finite-depth construction.

\subsection{A three-prime example}

Take \(d=2\) and
\[
 A_1=I_2,\qquad A_2=I_2+E_{11},\qquad A_3=I_2+E_{21},
\]
where \(E_{ij}\) is the corresponding matrix unit.
One may take any three distinct odd primes, so both nonidentity
maps are invertible at their assigned primes. Each pairwise
difference has rank one, hence every two-prime subproblem has
a compatible realization of rank three. But the images of
\(A_2-A_1\) and \(A_3-A_1\) span \(\Q^2\), and the three-prime
problem needs rank four. Its exact compatible index is
\(\prod_i P_i^2\).
The literal intersection still has rank one: the equalizer
consists of inputs with first coordinate zero. Thus both the
rank of the compatible span and the rank of the integral
intersection are invisible in a statement that merely
asserts compatibility on each pair of finite local images.

For a concrete finite comparison, at moduli \(5^a,7^b,13^c\)
one can interpolate the three maps entry by entry with the
Chinese remainder theorem, producing a rank-two rational
graph for each triple. Taking that graph at larger depth
changes its rational span. The rank-four lower bound is
about maps that preserve both endpoints when the depth grows,
not about reduction of the finite images. In fact those latter
images are compatible in the most direct possible sense:
a graph at one depth reduces to the graph of the same
integer matrix at all smaller depths.
\section{Augmented tests and a mixed obstruction}
\label{sec:flags}

The preceding example prescribes all local maps in advance.
A different loss of information occurs when an ambient
coefficient ring is replaced by a product of local tests.
We give a small difference-algebra model to distinguish the
two problems. The construction is characteristic zero and
does not require a Witt ring or an arithmetic degree.

\subsection{The quotient seen by the tests}

Let \(k\) be a field and let \(R_x,R_y\) be augmented
\(k\)-algebras, with maps \(\epsilon_x,\epsilon_y\) to \(k\)
that split their unit maps. Write \(I_x,I_y\) for the kernels.
The map
\[
 R_x\otimes_k R_y\longrightarrow R_x\times_k R_y,qquad
 f\otimes g\longmapsto
  (f\epsilon_y(g),\epsilon_x(f)g)
\]
is surjective and has kernel \(I_x\otimes_k I_y\).
Indeed the splitting identifies the source as a vector space
with \(k\oplus I_x\oplus I_y\oplus(I_x\otimes_k I_y)\)
and the target with the first three summands.
Products of operators supported in different augmentation
ideals therefore vanish in the two-test quotient.

In particular, for \(a\in I_x\), \(b\in I_y\),
let \(E=E_{12}\), \(F=E_{21}\) and consider matrices
\(1+aE\), \(1+bF\). The difference of their products is
\(ab[E,F]\), where \([E,F]=\operatorname{diag}(1,-1)\).
It can be nonzero in the source while the two matrices
commute in the quotient. This statement remains true for
semilinear steps when each shift fixes the coefficients
of the other step.

\subsection{A second-order test with finitely many poles}

Work over \(k=\mathbf C\) and take multiplicatively
infinite scalars \(\lambda,\mu\in k^\times\), for instance two
positive primes. Use the tensor product of the rings
\[
 R_x=k[x,(x-\lambda^i)^{-1}:i\in\Z],\qquad
 R_y=k[y,(y-\mu^j)^{-1}:j\in\Z].
\]
Every element has only finitely many possible pole positions
in each variable. The shifts \(s:x\mapsto\lambda x\),
\(t:y\mapsto\mu y\) are automorphisms, with the other
variable fixed, and preserve the augmentations at zero.
Choose \(a=x/(x-1)^2\), \(b=y/(y-1)^2\).
For a rational coefficient \(h\) in the tensor ring define
\[
 \mathcal R(h)=
 \sum_{i,j\in\Z}
 [(x-1)^{-2}(y-1)^{-2}],(s^i t^j h).
\]
Here coefficient extraction uses the two independent Laurent
expansions at \((1,1)\). The sum has finite support: a term
must have a pole in each variable and the possible positions
of each pole of \(h\) are finite. Reindexing gives
\(\mathcal R((1-t)h)=\mathcal R((s-1)h)=0\).
For \(ab\) just the pair \((0,0)\) contributes, with
coefficient one. This is the orbit-sum argument used in
discrete residue tests for rational differences; see
\cite{CS} for the general summability problem.

\begin{prop}\label{prop:mixed}
Let \(u,v\) be formal variables with \(u^2=v^2=0\).
There are no matrix corrections \(P_1,P_2\) over
\(R_x\otimes R_y\) for which the two semilinear steps
with matrices
\[
 A_s=1+u aE+uvP_1,\qquad A_t=1+v bF+uvP_2
\]
satisfy \(A_s s(A_t)=A_t t(A_s)\).
Their images in the two-test quotient commute with
\(P_1=P_2=0\).
\end{prop}
\begin{proof}
The \(uv\)-coefficient of the square equation is
\[
 (1-t)P_1+(s-1)P_2=-ab[E,F].
\]
Apply \(\mathcal R\) entrywise. The left side vanishes and the
right side is \(-[E,F]\ne0\). In the augmented quotient
\(ab=0\) by the kernel calculation, giving the last assertion.
\end{proof}

This is an obstruction for fixed first variations and one
specified pole class. It does not exclude other coefficient
rings, a different first-order problem, or comparisons with
meromorphic path changes in place of strict commutation.
The example makes explicit why appropriate finite or local
tests are not automatically faithful to a mixed-prime square.
It does not assert that these shifts are Frobenius operations
in an absolute arithmetic geometry.
\section{Which upgrades do the examples rule out?}

The comparisons above can be ordered by what they preserve,
not by the size of their ambient models.

\begin{enumerate}
\item \textbf{Keep evaluations, change the metric.}
In the character grid, geometric degree yields the same transform
as the two largest tests. The nonarchimedean index already exists
there but geometric degree ignores it. After number-field
specialization at fixed Euclidean coefficient metric the rank
formula survives and the transform collapses. Even an alternative
metric cannot keep the rectangular ranks and impose the two-band
saving while also retaining the stated recovery and affine slot
rules. The contradiction is a numerical consequence of those three
conditions together.

\item \textbf{Keep the ordinary Euclidean normalization, vary the
approximations.} The three-sublattice bound does not require the
standard coordinate metric. It applies to all stable Euclidean
approximating lattices with one rank-and-log-volume divisor. By
contrast, the rectangle bound uses near-coordinate structure and
requires standard integer norms (or explicitly controlled
distortion) and width subtraction. The former cannot be avoided
by relabeling coordinates, and the latter cannot be inferred merely
from a square of commuting linear injections.

\item \textbf{Keep local input, increase the depth.}
The two-prime cost problem allows the generic relation to vary,
while the common-span problem does not. Replacing a low-rank graph
by a larger relation gives genuinely nested lattices, not only
compatible finite images. The many-prime rank formula computes
the necessary added dimensions. None of these constructions derives
the local maps internally.

\item \textbf{Keep the full coefficient ring.}
The augmented quotient can erase the product measuring a
noncommuting square. A proof on that quotient needs a separate
lifting argument. The mixed residue shows why a repair by finite
pole corrections fails for the particular opposite directions
above.
\end{enumerate}

These are obstructions to different upgrades. In particular it
would be incorrect to combine them into a single impossibility
theorem for a general arithmetic category. A two-scale degree
theory is outside the unscaled covolume obstruction; a richer
generic relation is outside the low-rank graph obstruction;
a different shift action or pole class is outside the mixed
residue computation.

The remaining geometric question is to produce a common global
object whose local restrictions are not merely prescribed, whose
degree accounts for the required local losses, and whose comparisons
are compatible without killing the mixed data. None of the examples
in this paper supplies such an object. They give explicit criteria
against which a proposed construction can be checked.

\medskip
\noindent\textbf{Methodology.}
OpenAI ChatGPT assisted in organizing the synthesis, drafting,
checking proofs, and screening references. No archive scripts or
finite computations are needed for the proofs of the stated
theorems. An audit of those scripts and independent human review
are separate from the present work.

\end{document}